\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[margin=1.16in,headheight=14pt]{geometry}
\usepackage{graphicx,booktabs}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174C70}
\definecolor{pine}{HTML}{146159}
\usepackage[colorlinks=true,linkcolor=navy,urlcolor=navy,citecolor=pine]{hyperref}
\hypersetup{pdftitle={The least-perimeter partition of the sphere into five equal areas},
            pdfauthor={Yao Xu}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\sphere}{S^2}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\degree}{^{\circ}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\begin{document}
\title[Five equal areas on the sphere]{The least-perimeter partition of the sphere\\
into five equal areas}
\author{Yao Xu}
\address{Independent researcher}
\thanks{ORCID \href{https://orcid.org/0009-0002-9474-642X}{0009-0002-9474-642X}}
\begin{abstract}
We prove the Cox--Flikkema conjecture for five equal areas on the unit
sphere. Among all partitions of the sphere into five measurable regions
of equal area, which may be disconnected, the total interface length is
minimized, uniquely up to isometry, relabeling and null sets, by a
partition into two polar triangles and three quadrilaterals. The minimum
lies strictly between 13.43037877429477 and 13.43037877429478. The proof
finds one large face in each region and bounds the spread of the
pressures, the Lagrange multipliers of the area constraints, by a finite
rational certificate: linear inequalities in the lengths of the
interfaces between large and small faces, valid for any number of
faces. A sharp chord estimate then excludes small faces and forces the
interface network of a triangular prism. A conformal normalization,
combined with the equal areas, proves uniqueness.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

How short can the interfaces be in a partition of the round sphere into
\(N\) equal areas? For \(N=2\) a great circle is optimal by the
spherical isoperimetric inequality, which goes back to Bernstein
\cite{Bernstein}; see also \cite[Theorem~1.13]{MN}. For \(N=3\), the equal-area case of
Masters's spherical double-bubble theorem \cite{Masters} gives three
great semicircles meeting at \(120\degree\); Quinn gives a direct proof
of this case \cite[Proposition~3.1]{Quinn}. Engelstein \cite{Engelstein}
proved the tetrahedral partition optimal for \(N=4\), Bogosel
\cite{Bogosel} gave a computer-assisted proof that the spherical cube is
optimal for \(N=6\), and Hales \cite{Hales} proved the dodecahedral case
\(N=12\).

All these minimizers have geodesic edges. For five regions,
Cox \cite{Cox} computed a partition whose interface network is the graph
of a triangular prism, with two polar triangles joined by three
quadrilaterals, and Cox and Flikkema
\cite[\S4 and corrigendum, pp.~24--25, Fig.~9]{CF} conjectured that it
is optimal. Their corrected numerical perimeter is \(13.430\). Bogosel
and Oudet \cite[\S4, Table~1]{BO} obtained \(13.4304\) numerically with
circular-arc edges. Here the edges cannot all be geodesic: a geodesic
triangle with three \(120\degree\) angles has area \(\pi\), more than
\(4\pi/5\). We describe the curved edges exactly and prove the
conjecture.

Write \(x=(x_H,z)\in\sphere\subset\R^2\times\R\). Let \(v_1,v_2,v_3\)
be horizontal vectors of length \(1/\sqrt3\) spaced \(120\degree\) apart.
Set \(a=1/(2\sqrt3)\), \(b=\sqrt{2/3}\) and \(h=\sqrt{b^2+k^2}\).
For \(k>-a\), define \(\mathcal P_k\) by assigning each point to the
largest of the five functions
\begin{equation}\label{eq:scores}
 hz-k,\qquad -hz-k,\qquad v_j\cdot x_H\quad(1\le j\le3).
\end{equation}
Ties occur on a null set. We call the first two regions the polar caps
and the other three the belt regions.

\begin{theorem}\label{thm:main}
There is a unique \(k_*>-a\) for which \(\mathcal P_{k_*}\) has five
equal areas. Among all measurable partitions \(E_0,\ldots,E_4\) of
the unit sphere with \(|E_i|=A=4\pi/5\), this partition uniquely
minimizes \(J=\tfrac12\sum_{i=0}^4 P(E_i)\) up to isometry,
relabeling and changes on null sets. Here \(P\) is intrinsic perimeter,
the total variation of the indicator. The minimum satisfies
\[
 13.43037877429477<J_{\min}<13.43037877429478.
\]
\end{theorem}

\begin{figure}[t]
\centering
\includegraphics[width=.94\textwidth]{views.pdf}
\caption{The equal-area partition viewed from the north pole and from
the equator, and its dual graph. The signs denote the caps and the
numbers denote the belt regions.}\label{fig:model}
\end{figure}

The factor \(1/2\) counts each interface once. We allow disconnected
regions. The main difficulty is to show that a minimizer has just five
\emph{faces}, the connected components of the regular open regions.

We follow Engelstein's strategy of locating one large face of each label
and comparing pressures. The remaining faces, which we call small, have
total perimeter less than two. We record the length between each pair of labels according to
whether the face on each side is large or small. Gauss--Bonnet and
isoperimetric inequalities for cuts give linear inequalities in these
lengths once we bound the normalized pressures in a box. A finite
certificate forces two large triangles and a pressure spread below
\(1/2\). Every side of either triangle then has Euclidean chord at least
one. A small face sharing such a side would have perimeter at least
two, a contradiction.

This forces the prism graph. To recover the geometry we use homogeneous
circle coordinates as in Milman and Neeman \cite[\S\S6, 10]{MN}.
After a conformal change of coordinates, the supporting circles and the
side of each circle on which the adjacent faces lie determine the arcs. Equal areas force this change
to be an isometry. Section~\ref{sec:certificate} gives the exact
arithmetic checks. Decimal constants in inequalities are exact
rational numbers, not rounded values.

\section{The polar family}\label{sec:model}

For a horizontal unit vector \(w\) put \(B(w)=\max_j v_j\cdot w\),
so \(a\le B(w)\le 2a\). On the northern half of the meridian
\(x=(w\sin\theta,\cos\theta)\) the northern score exceeds the southern
one away from the equator. The change from cap to belt occurs at
\[
 h\cos\theta-B(w)\sin\theta=k,\qquad 0<\theta<\pi/2.
\]
The left side decreases strictly from \(h>k\) to \(-B(w)<k\).
The southern cap is the equatorial reflection of the northern cap.
Where the maximizing index in \(B\) changes, two belt regions meet
along the intervening meridian. This gives the two triangles and three
quadrilaterals in Figure~\ref{fig:model}.

For each adjacent pair the difference of the functions in
\eqref{eq:scores} has the form \(m\cdot x-c\) with \(|m|^2-c^2=1\).
On its zero circle the tangential gradient \(n=m-cx\) is the unit
normal toward the positive side. Differentiating along arclength gives
geodesic curvature \(c\) toward this normal. At a triple point the three
cyclic normals are unit vectors summing to zero, so the angles are
\(120\degree\).

The northern triangle has three congruent sides of length \(\ell\)
and inward curvature \(k\). Gauss--Bonnet gives area \(\pi-3k\ell\).
This area is continuous and strictly decreasing in \(k\), since the
derivative of \(h\cos\theta-B(w)\sin\theta-k\) with respect to \(k\)
is \((k/h)\cos\theta-1<0\). At \(k=0\) the area is \(\pi\), so we
need only consider \(k>0\).

At a northern corner \(B=a\). Its height \(t\) and the side length satisfy
\begin{equation}\label{eq:polar}
 t=\frac{kh+1/4}{k^2+3/4},\qquad
 \ell=\frac{2}{\sqrt{1+k^2}}\arcsin
       \sqrt{\frac{3(1+k^2)(1-t^2)}4}.
\end{equation}
The first formula solves \(ht-a\sqrt{1-t^2}=k\), with the larger
quadratic root selected by \(ht\ge k\). For the second, the chord has
length \(\sqrt{3(1-t^2)}\) and the circle has radius \(1/\sqrt{1+k^2}\).
Increasing \(B\) decreases the crossing colatitude. The entire side
therefore has height at least \(t\), strictly above the height
\(kh/(1+k^2)\) of the circle center. This selects the minor arc.

The area equation is \(k\ell=\pi/15\). The interval calculation in
Section~\ref{sec:certificate} shows that \(k\ell-\pi/15\)
is negative at the left endpoint and positive at the right endpoint of
the bracket
\[
 0.11861488286381908<k_*<0.11861488286381911.
\]
Continuity and strict monotonicity of the area give existence and
uniqueness. Reflection gives the other polar area, and rotation makes
the remaining three areas equal. Each meridian segment has length
\(2\arcsin t\). Thus
\[
 J_*=6(\ell+\arcsin t)\quad\text{at }k=k_*.
\]
Evaluating on the root interval gives the bounds in
Theorem~\ref{thm:main} for \(J_*\). In particular every minimizer
satisfies \(J<13.432\).

\section{The interface network}\label{sec:network}

\subsection{Faces and pressures}
We may discard competitors of infinite perimeter. A minimizer exists,
and every minimizer has the following regularity after changes on null
sets. The regions are open, with a finite network of arcs of constant
geodesic curvature meeting in threes at \(120\degree\), possibly
together with closed circles. At a triple point the three sectors have
distinct labels. The measure
\[
 \mu=\tfrac12\sum_i |D\chi_{E_i}|
\]
is arclength with unit multiplicity and has the closed network as support.

These facts follow from Morgan \cite[Theorem~2.3, Steps 2--4 of its proof,
and \S2.4]{Morgan}. The proof gives regularity for any minimizing
solution and extends to compact smooth surfaces. Alternatively, apply
Milman and Neeman \cite[Theorems~2.3, 2.4, 2.15 and Lemma~2.20]{MN}
with constant probability density on \(\sphere\), which scales all areas
and perimeters by a common factor. In dimension two the strata
\(\Sigma^3,\Sigma^4\) are empty. Only smooth points and triple points
remain.

Each \emph{label} \(i\) has a pressure \(p_i\), common to all its
faces, such that an interface between labels \(i\) and \(j\) has
curvature \(p_i-p_j\) toward \(i\). Indeed, a variation near the interior of an edge transfers
area between the incident labels. The label adjacency graph is connected,
as one sees by joining interior points by a path transverse to the
network and avoiding the vertices. Thus these transfers span the
zero-sum space, giving full rank after omitting one area constraint.
For a normal speed \(f\) into \(i\), with curvature \(\kappa\) toward
\(i\), first variation gives
\[
 \delta J=-\int\kappa f,\qquad
 \delta |E_i|=-\int f,\qquad \delta |E_j|=\int f.
\]
Stationarity of \(J-\sum_i p_i|E_i|\) gives the claimed sign.

\subsection{Rotations and first contact}\label{sec:contact}
Connectedness of the total boundary also follows from
Milman and Neeman \cite[Theorem~1.1]{MNconnected}. We give the rotation
argument here because the same reasoning will exclude repeated edges
of the dual. Compare Quinn \cite[Lemmas~2.7, 2.10 and 2.11]{Quinn}
and Bogosel \cite[Lemma~3]{Bogosel}.

While the network moves through embeddings, its labeling follows by
isotopy. The derivative of the area of each label is the flux along
its oriented boundary. For the rotation field \(X(x)=u\times x\)
and the standard sphere area form \(\omega\),
\[
 \iota_X\omega=d(u\cdot x).
\]
Thus a rotating arc contributes the difference of the endpoint heights
along the axis \(u\). Tangential motion contributes zero. The same flux
formula follows by summing swept strips, since neighborhoods of the
vertices of radius proportional to the time increment contribute only
to second order. In our motions each piece is rigid or slides along
a fixed circle. An ambient isotopy exists locally in time by taking the
rigid velocity near the moving vertices, zero near the fixed ones and
interpolating tangentially on the joining arcs, then extending smoothly
in tubes.

\begin{lemma}\label{lem:contact}
Suppose such a motion from a minimizer preserves all areas and total
length. Assume the parametrized arcs converge smoothly up to a first
contact, allowing one joining edge to shrink to a point. Neither a
contact of distinct graph points nor such an edge collapse is possible.
\end{lemma}

\begin{proof}
By compactness in \(BV\), along a sequence of times approaching contact
the partitions converge in \(L^1\) to a partition of the prescribed
areas. The length measures converge weakly to the sum \(\nu\) of
the arclength measures of the limiting arcs with multiplicities.
This measure has mass \(J\). Local lower semicontinuity of total
variation gives \(\mu_{\rm lim}\le\nu\) for the interface measure of
the limit partition. Minimality gives \(\mu_{\rm lim}(\sphere)\ge J\),
so the limit is minimizing and \(\mu_{\rm lim}=\nu\).

A positive-length overlap would contradict unit multiplicity. Otherwise
two distinct graph points meeting give at least four incident half-arcs,
since an interior point contributes two and a vertex three. If one
joining edge collapses, its two trivalent ends alone leave four
half-arcs. Even at tangency these are distinct germs in the support
of \(\nu\), since two circular arcs without a common interval have
isolated intersections. In a sufficiently small punctured neighborhood
the regular network supporting \(\mu_{\rm lim}\) has just two or three
branches. This contradicts equality of the measures.
\end{proof}

If the network were disconnected, rotate a whole connected component
toward a point of another until first contact. The oriented arcs of each
label on the moving component form cycles. Their flux vanishes, so areas and length
are preserved, and Lemma~\ref{lem:contact} excludes the first contact.
Hence the network is connected.

A lone circle cannot separate five labels. The network is therefore a
connected cubic graph embedded in the sphere. It has no bridge, since a
bridge has the same complementary face on both sides. A loop at a cubic
vertex would force a bridge. A cut vertex would likewise leave a part
attached by just one of its three incident edges. Consequently each
face is a disk with simple boundary.

\subsection{Circle coordinates and the dual}\label{sec:dual}
Give \(\R^3\times\R\) the bilinear form
\[
 \langle(m,c),(m',c')\rangle=m\cdot m'-cc'.
\]
For an edge between faces \(F,G\) let \(n\) be the unit normal toward
\(F\), and set \(c=p_F-p_G\), using the label pressures. The Frenet
equation makes \(m=n+cx\) constant on the edge. The vector \(U_{FG}=(m,c)\)
has squared norm one. The edge lies on the circle
\(\langle U_{FG},(x,1)\rangle=0\) with \(F\) locally on its positive
side. Reversing the faces negates the vector. Around each vertex
the three cyclic vectors sum to zero by the angle condition and
telescoping of pressures. Hence there are vectors \(V_F\) indexed by
\emph{faces} such that on every edge
\begin{equation}\label{eq:potentials}
 U_{FG}=V_F-V_G .
\end{equation}
Indeed, the dual is a cell decomposition of the sphere. The boundary
sums vanish on its triangular cells, so integration along dual paths is
independent of path. We may choose the last coordinates of the \(V_F\)
to be the label pressures.

\begin{lemma}\label{lem:dual}
The dual of the network is a simple triangulation. Each face has at
least three sides, and no two triangular faces share a side.
\end{lemma}

\begin{proof}
Suppose two edges separate the same faces \(F,G\). By
\eqref{eq:potentials} both lie on one circle \(C\), oriented in the
same direction with \(F\) on the left. Join interior points of the
two edges through \(F\) and back through \(G\) by a simple closed curve
crossing only these edges, transversely. This gives a two-edge cut.
Each side contains a vertex, since each of the two paths along
\(\partial F\) between the crossing points contains a vertex.

Rotate the subgraph on one side about the axis of \(C\), keeping the
other side fixed. Continue the two joining edges along \(C\). One is
directed into the rotating side and the other out of it, since
\(\partial F\) crosses the cut twice. One shortens at the same constant
speed as the other lengthens. The normal flux on these joining edges
is zero. All open moving boundary chains have their endpoints on
\(C\), at the same axial height, and closed chains have zero flux.
Thus all label areas stay fixed. Small rotations preserve the embedding
by compactness away from the vertices and the unchanged angles there.
The shortening edge would vanish in finite time. The first loss of
embeddedness, either then or earlier, contradicts Lemma~\ref{lem:contact}.

There are no dual loops since the labels on the two sides of an edge
are distinct. The dual is therefore a simple triangulation with at least
five vertices. Every degree is at least three. Two adjacent degree-three
vertices would have the same two remaining neighbors. Their incident
triangles would close up to a tetrahedral sphere, leaving no room for
any other vertex.
\end{proof}

\section{Five large faces}\label{sec:large}

Write \(C(s)=\sqrt{s(4\pi-s)}\). The spherical isoperimetric inequality
bounds the perimeter of any set of area \(s\) below by \(C(s)\).
This bound also follows from Section~\ref{sec:network}: in the
two-label problem with \(0<s<4\pi\), the rotation argument of
Section~\ref{sec:contact} gives a connected minimizing network. There can be no triple points, so this network
is one circle, of length \(C(s)\).

\begin{lemma}\label{lem:large}
Each label has a unique face of area greater than \(A-u\), where
\(u=0.325\). Call these faces \emph{large} and all others \emph{small}.
For label \(i\) let \(t_i\) be the total area of its small faces and
\(r_i\) the sum of their perimeters. Then
\begin{equation}\label{eq:residual}
 t_i\le 0.163r_i,\qquad P(E_i)\ge 5.026+0.85r_i,\qquad
 R\coloneqq\sum_i r_i<2.
\end{equation}
\end{lemma}

\begin{proof}
Different faces of one label share no edge, so their perimeters add.
If the largest face of some label has area \(s\in[u,A-u]\), concavity
gives
\[
 2J\ge 4C(A)+C(s)+C(A-s)
     \ge 4C(A)+C(u)+C(A-u)>26.8663.
\]
If \(s<u\), apply \(C(x)/x\ge C(u)/u\) to each face of that label to
obtain \(2J\ge4C(A)+AC(u)/u>26.864\). Both cases contradict
\(2J<26.864\). Thus \(s>A-u\), and \(u<A/2\) gives uniqueness.

Since \(0\le t_i<u\), the inequalities \(C(t_i)\le r_i\) and
\(u/C(u)<0.163\) give the first bound of \eqref{eq:residual}.
Chord interpolation for \(C(A-t)\) at \(0,u\) gives
\(C(A-t_i)\ge C(A)-0.81t_i\), as \(C(A)-C(A-u)<0.81u\).
Consequently
\[
 P(E_i)\ge C(A-t_i)+r_i
 \ge C(A)+(1-0.81\cdot0.163)r_i.
\]
Now \(C(A)=8\pi/5>5.026\) and \(1-0.81\cdot0.163>0.85\).
Summing the stronger bound before rounding gives
\[
 R\le\frac{2J-5C(A)}{1-0.81\cdot0.163}
   <\frac{26.864-5C(A)}{1-0.81\cdot0.163}<1.9947 .
 \qedhere
\]
\end{proof}

Order the labels so that \(p_0\ge p_1\ge\cdots\ge p_4\), breaking ties
arbitrarily. Let \(n_i\) be the number of sides of the large face of
label \(i\), and \(K_i\) its integrated signed inward geodesic curvature.
Every exterior angle is \(\pi/3\), so Gauss--Bonnet gives
\begin{equation}\label{eq:GB}
 K_i=\sum_{e}(p_i-p_{j(e)})\ell_e
     =(6-n_i)\pi/3-A+t_i ,
\end{equation}
where the sum runs over the sides of this face, of lengths \(\ell_e\)
and opposite labels \(j(e)\). This is positive for a triangle and
negative otherwise, since \(2\pi/3-A+u<0\).

Let \(T\) be the set of labels whose large face is triangular.
Since \(K_0\ge0\) and \(K_4\le0\), we have \(0\in T\), \(4\notin T\)
and \(D\coloneqq p_0-p_4>0\). By Lemma~\ref{lem:dual}, three large
triangles would use disjoint edges of total length at least
\(3C(A-u)>13.432\), as \(C\) is increasing on \([0,A]\). Hence
\[
 T\in\bigl\{\{0\},\{0,1\},\{0,2\},\{0,3\}\bigr\}.
\]

\section{Bounding the pressure spread}\label{sec:pressure}

\begin{lemma}\label{lem:spread}
If \(|T|=1\), then \(D<0.355\). If \(|T|=2\), then \(D<1/2\).
\end{lemma}

\begin{proof}
Suppose \(D\ge D_0\), with \(D_0=0.355\) or \(1/2\), respectively.
Normalize the pressures by
\[
 d_i=\frac{p_i-p_4}{D},\qquad
 1=d_0\ge d_1\ge d_2\ge d_3\ge d_4=0,\qquad Z=1/D.
\]
There are ten unordered pairs of labels. For each \(i<j\) and
\(s,t\in\{0,1\}\) let \(L_{ijst}\) be the total length of interfaces
between these labels for which the incident faces have types \(s,t\),
respectively. Type \(0\) means large and type \(1\) means small.
The forty lengths and \(Z\) are nonnegative. They suffice for the
argument regardless of the number of small faces.

For a set \(S\) of labels, let \(W(S)\) be the length separating their
union from its complement. It is the sum of \(L_{ijst}\) over types
with exactly one of \(i,j\) in \(S\). Also
\[
 \sum_{a\in S} r_a
 =\sum_{ijst}(s\ind_{i\in S}+t\ind_{j\in S})L_{ijst}.
\]
Thus an edge between small faces occurs twice in \(R\).
Lemma~\ref{lem:large} and the two-label cut bound
\(W(\{i,j\})\ge C(2A)>6.156\) give the constraints
\begin{equation}\label{eq:base}
 \begin{gathered}
 \sum_{ijst}L_{ijst}\le13.432,\qquad R\le2,\qquad Z\le1/D_0,\\
 W(\{i\})\ge5.026+0.85r_i,\qquad W(\{i,j\})\ge6.156\quad(i<j).
 \end{gathered}
\end{equation}
The singleton bounds hold for all five labels. If \(T=\{i,j\}\)
with \(i<j\), also impose \(L_{ij00}\le0\) by Lemma~\ref{lem:dual}.

\subsection*{Curvature inequalities}
Consider an ordered pressure vector in a box \(l_i\le d_i\le h_i\).
To bound \(Z\sum_{a\in S}K_a\) below, select the \(i\) side of an
interface of type \((i,j,s,t)\) when \(i\in S\) and \(s=0\). Select
the \(j\) side when \(j\in S\) and \(t=0\). If both sides are selected,
the curvatures cancel exactly. If just one is selected, its normalized
curvature is \(d_i-d_j\) or \(d_j-d_i\). A lower bound for the
coefficient of \(L_{ijst}\) is therefore
\[
 f_{ijst}(S)=
 \begin{cases}
  \max(0,l_i-h_j)&\text{only the \(i\) side is selected},\\
  l_j-h_i&\text{only the \(j\) side is selected},\\
  0&\text{both or neither}.
 \end{cases}
\]
On the other hand, \(\pi-A<0.629\), \(2\pi/3-A<-0.418\) and
\(Zt_i\le0.163r_i/D_0\). Using \eqref{eq:GB} and rounding the last
coefficient up to \(0.166/D_0\) gives
\begin{equation}\label{eq:flux}
 \sum_{ijst} f_{ijst}(S)L_{ijst}
 \le Z\sum_{i\in S} c_i+\frac{0.166}{D_0}\sum_{i\in S}r_i,
 \qquad
 c_i=\begin{cases}
  0.629&i\in T,\\
  -0.418&i\notin T.
 \end{cases}
\end{equation}
Use these inequalities for the five singletons and the four initial
segments of sizes two through five.

\subsection*{A finite contradiction}
The certificate \code{pressure.json} gives a binary tree for each \(T\).
The root box fixes \(d_0=1,d_4=0\) and gives the other coordinates
the interval \([0,1]\). At each internal node bisect a widest
coordinate, choosing the first in case of a tie. In the lower half reduce
all subsequent upper bounds to at most the midpoint. In the upper half
raise all earlier lower bounds to at least the midpoint. By the ordering
of the pressures these two closed boxes cover all ordered points of the
parent, including the splitting plane. The verifier constructs the boxes
recursively and requires both children at every split.

At each leaf, write all rows with sense \(\le\), including the
nonadjacency row when present. The leaf specifies nonnegative integer
multipliers for these rows. Their sum with these weights has the form
\[
 \sum_e a_e L_e+gZ\le b',
\]
where \(e\) runs through the forty types. Nonnegativity and the upper
bounds on \(\sum L_e\) and \(Z\) in \eqref{eq:base} give a lower bound
on the left side. The verifier checks the strict separation
\begin{equation}\label{eq:separation}
 13.432\min(0,\min_e a_e)+\min(0,g)/D_0>b'.
\end{equation}
Because of the first term, the combined coefficients need not all be
nonnegative.
Only the integer multipliers and the tree shapes are supplied.

The rational calculation in Section~\ref{sec:certificate} verifies
\eqref{eq:separation} at all \(15+19+30+9=73\) leaves. Every ordered
pressure vector thus leads to a contradiction.
\end{proof}

\begin{proposition}\label{prop:two}
There are two large triangles, and \(D<1/2\).
\end{proposition}
\begin{proof}
With only one large triangle, \eqref{eq:GB} gives
\[
 \sum_i K_i\le\pi+4(2\pi/3)-5A+\sum_i t_i
             =-\pi/3+\sum_i t_i.
\]
The curvatures on the two sides of each edge cancel. The total signed
curvature of the small faces is therefore at least
\(\pi/3-0.166R>2\cdot0.355\) by \eqref{eq:residual}. It is at most
\(DR<2\cdot0.355\) by Lemma~\ref{lem:spread}. This excludes the
one-triangle case, and the same lemma gives the desired spread.
\end{proof}

\section{A chord bound and the prism graph}\label{sec:chord}

\begin{lemma}\label{lem:chord}
Let a triangular face have angles \(120\degree\) and sides of constant
signed inward curvatures \(k_i,k_j,k_m\). If the diameter of
\(\{0,k_i,k_j,k_m\}\) is at most \(1/2\), the Euclidean chord of
every side has length at least one.
\end{lemma}

\begin{proof}
Traverse side \(i\) from its meeting with \(j\) at \(X\) to its
meeting with \(m\) at \(Y\). Denote its unit tangents in this direction
by \(T_X,T_Y\). Write \(R_i=\sqrt{1+k_i^2}\) and
\(\tau=R_i\ell_i\) for the angle swept on its circle. We have
\(0<\tau<2\pi\), allowing major arcs.

Let \(m_i,m_j,m_m\) be the spatial circle vectors pointing toward
the triangle as in Section~\ref{sec:dual}. Adjacent inward normals
have dot product \(1/2\). At the third corner this gives
\(m_j\cdot m_m-k_jk_m=1/2\). Writing \(\sigma=\sqrt3/2\), at the
other two corners we have
\[
 \begin{aligned}
 m_j&=m_i/2+(k_j-k_i/2)X+\sigma T_X,\\
 m_m&=m_i/2+(k_m-k_i/2)Y-\sigma T_Y .
 \end{aligned}
\]
Indeed, side \(i\) starts into the positive side of \(j\) and finishes
from the positive side of \(m\). Put
\[
 u=(k_j-k_i/2)/R_i,\qquad v=(k_m-k_i/2)/R_i.
\]
The circle has radius \(1/R_i\), whence
\[
 X\cdot Y=1+\frac{\cos\tau-1}{R_i^2},\qquad
 T_X\cdot Y=-X\cdot T_Y=\frac{\sin\tau}{R_i},\qquad
 T_X\cdot T_Y=\cos\tau .
\]
Substituting in the third-corner relation yields
\[
 (uv-3/4)\cos\tau+\sigma(u+v)\sin\tau=1/4+uv.
\]
Equivalently, \(q=\cot(\tau/2)\) satisfies
\begin{equation}\label{eq:cot}
 q^2=\sqrt3(u+v)q+1/2-2uv.
\end{equation}

Set \(d=|k_i|\). Both \(k_j\) and \(k_m\) belong to the intersection
of the intervals of radius \(1/2\) about \(0\) and \(k_i\). This
intersection has midpoint \(k_i/2\) and radius \(M=(1-d)/2\).
Since \(R_i\ge1\), we have \(|u|,|v|\le M\).
We may assume \(q\ge0\) in \eqref{eq:cot} by changing the signs of
\(q,u,v\) together. For \(q>1\) the right side increases in both
\(u\) and \(v\). Substituting \(u=v=M\) and solving the resulting
quadratic inequality gives
\[
 q\le\sqrt3 M+\sqrt{M^2+1/2}\le\sqrt3(1-d/2).
\]
The last bound holds also for \(0\le q\le1\). For \(0\le d\le1/2\),
\[
 (1+d^2)\bigl(1+3(1-d/2)^2\bigr)
 =4+d\bigl(-3+19d/4-3d^2+3d^3/4\bigr)\le4.
\]
Thus \(|X-Y|=2/(R_i\sqrt{1+q^2})\ge1\).
\end{proof}

\begin{remark}
The constant is sharp. In coordinates \((x,y,z)\) on \(\sphere\)
take the triangle defined by \(z>0\) and \(\sqrt3 x\pm y+z>1\) for
both signs. At each height \(0<z<1\) the allowed longitudes form one
interval about zero, given by
\[
 \sqrt3\cos\phi-|\sin\phi|>\sqrt{(1-z)/(1+z)}.
\]
Indeed, for \(-\pi\le\phi\le\pi\) the left side is positive only if
\(|\phi|<\pi/3\), where it decreases with \(|\phi|\).
The vertices are the north pole and \((\sqrt3/2,\pm1/2,0)\).
The normalized circle vectors have spatial parts \((0,0,1)\) and
\((\sqrt3,\pm1,1)/2\), with curvatures \(0,1/2,1/2\), respectively.
The adjacent inward normals have dot product \(1/2\) at each corner.
The equatorial chord has length one.
\end{remark}

\pagebreak[3]
\begin{proposition}\label{prop:prism}
Every minimizing partition has one face per label, and its network
is the graph of a triangular prism.
\end{proposition}
\begin{proof}
For either large triangle the four numbers in Lemma~\ref{lem:chord}
are \(0\) and the differences between its pressure and the pressures
of its three neighbors. Their diameter is at most \(D<1/2\). A small face sharing
a side with the triangle would have two boundary paths between its
endpoints, each at least as long as their Euclidean chord. Its perimeter
would be at least two, contradicting \eqref{eq:residual}.

By Lemma~\ref{lem:dual} the large triangles are nonadjacent and each
has three distinct neighbors. They must therefore have the same three
neighbors, the other large faces. In the dual triangulation the two
degree-three vertices have the same three-cycle as their link.
Their closed stars are triangular disks with exactly this common
boundary. Together they fill the sphere, since each edge already has
both incident triangles and the triangle adjacency graph is connected.
The dual is the triangular bipyramid of Figure~\ref{fig:model}, so the
original graph is a prism with exactly five faces.
\end{proof}

\section{Rigidity of the equal-area prism}\label{sec:rigidity}

We now use \(+,-\) for the triangular faces and \(1,2,3\) for the belt
faces, independently of pressure order. We use the circle vectors
only through the following local side information. At a vertex of faces \(F,G,H\)
the \(FG\) edge leaves into the negative side of the form
\(\langle V_H-V_F,(x,1)\rangle\), by the three \(120\degree\) sectors.
This determines the outgoing tangent on its circle, since the incident
circles meet transversely.

\begin{proposition}\label{prop:normal}
A prism as in Proposition~\ref{prop:prism} can be carried to
\(\mathcal P_k\) for some \(k>-a\) by a conformal transformation of
the sphere induced by a Lorentz isometry.
\end{proposition}

\begin{proof}
A Lorentz isometry \(U\) preserving time orientation acts on the sphere by
\[
 U(x,1)=\lambda(x)(x',1),\qquad \lambda(x)>0.
\]
The inverse diffeomorphism is induced by \(U^{-1}\). In the
differential of the right side, the term proportional to \((x',1)\)
is null and orthogonal to
\((dx',0)\). Hence \(|dx|^2=\lambda(x)^2|dx'|^2\), and the length
factor is \(1/\lambda(x)\). The last row of \(U\) gives
\(\lambda(x)=\alpha+\beta\cdot x\) with \(\alpha>|\beta|\). The
transformed circle vectors are \(U(V_F-V_G)\), with the same positive
side convention by invariance of the pairing. Thus angles and the local
sector information persist.

Translate all the \(V_F\) by a common vector to put the belt centroid
at the origin. Among \(+,1,2,3\) all six pairs are adjacent, so all
squared differences are one by \eqref{eq:potentials}. The three
differences from any one of these four vectors have Gram matrix with
diagonal entries one and off-diagonal entries \(1/2\). This is positive
definite, so their span is a Euclidean three-space for our form.
Take an orthonormal basis there and complete it with a future unit
timelike vector. By a Lorentz transformation and a choice of spatial
axes, the four vectors become
\[
 V_j=(v_j,0,0)\quad(1\le j\le3),\qquad V_+=(0,b,0),
\]
in horizontal, vertical and time coordinates. The three unit squared
differences from \(V_-\) to the belt vectors imply that its horizontal
component vanishes and
\[
 V_-=(0,g,c),\qquad g^2-c^2=b^2 .
\]

\emph{The upper triangle.}
Its edges are now geodesic. At the corner incident to belt faces \(j,l\),
let \(w\) be the unit direction of \(v_j+v_l\). Then
\(v_j\cdot w=v_l\cdot w=a\). The two possible positions are
\[
 \pm X_{jl},\qquad X_{jl}=(w\sin\theta_0,\cos\theta_0),\qquad
 b\cos\theta_0=a\sin\theta_0,\quad\cos\theta_0=1/3 .
\]
The three positive choices have pairwise dot products \(-1/3\).
For a geodesic triangle with \(120\degree\) angles, \eqref{eq:cot}
gives \(\cot^2(\tau/2)=1/2\), so the endpoints of every side have
dot product \(-1/3\). The three signs must therefore agree.

At a positive choice \(X_{jl}\), the short great-circle arc along
the \(+j\) circle to the next positive corner starts into the required
side of the \(+l\) circle. Indeed, the form \(bz-v_l\cdot x_H\)
vanishes at \(X_{jl}\) and is strictly positive at the next point,
where the omitted belt score is strictly smaller. It is positive on
the intervening short arc by positive linear interpolation followed
by normalization. At the antipodal choices the short arc starts into
the wrong side. All three arcs would then have to be major, and two
would meet again at the antipode of their common endpoint. Embeddedness
therefore forces the positive choices and the short arcs.

\emph{The meridians.}
From \(X_{jl}\) the \(jl\) edge follows
\(x=(w\sin\theta,\cos\theta)\) with \(\theta\) increasing, since it
must leave the upper face. At its lower endpoint we need
\[
 \psi(\theta)=g\cos\theta-a\sin\theta-c=0,\qquad \psi'(\theta)>0.
\]
The incoming belt edge approaches from the negative side of the lower
score difference, and the crossing is transverse. Neither pole is a
root, since \(|c|<|g|\). At a root in \((0,\pi)\) we have
\[
 \psi'(\theta)=\frac{c\cos\theta-g}{\sin\theta}.
\]
If \(g>0\), this is negative, so all three meridian edges would pass
through the south pole, contrary to embeddedness. Thus \(g<0\).

To rule out even a single edge passing the pole, extend the parameter
\(\theta\) around each full great circle. Since \(|c|<\sqrt{g^2+a^2}\),
\(\psi\) has exactly one positive-derivative zero modulo \(2\pi\).
All three edges start at the same parameter \(\theta_0\) and must end
at this same zero modulo \(2\pi\). Each sweep is strictly between zero
and \(2\pi\) by embeddedness, so the sweeps coincide. At least one edge
stops before the south pole, and hence all do.

\emph{Symmetrizing the caps.}
Write \((g,c)=(-b\cosh\eta,b\sinh\eta)\). Apply the Lorentz
transformation on vertical and time coordinates
\[
 (z,s)\longmapsto
 (z\cosh r+s\sinh r,\ z\sinh r+s\cosh r),\qquad r=\eta/2 .
\]
It fixes the belt vectors. The polar vectors now have vertical and time
coordinates \((h,k)\) and \((-h,k)\), with \(h=b\cosh r\) and
\(k=b\sinh r\). This map preserves each open half-meridian and its
order, as it fixes the poles and preserves the horizontal direction.
The new upper and lower endpoints satisfy, respectively,
\[
 h\cos\theta-a\sin\theta-k=0,\qquad
 -h\cos\theta-a\sin\theta-k=0 .
\]
Each equation has opposite signs at the poles and a fixed nonzero
derivative sign at every root in \((0,\pi)\), by the derivative formula
above with \(|k|<h\). Thus each has a unique root there. They are
equatorial reflections with the upper endpoint first. It follows that
the upper endpoint has \(\theta<\pi/2\), and then \(k>-a\) by strict
decrease of \(h\cos\theta-a\sin\theta\) on the northern half.

We have matched all vertices and intervening meridians with
\eqref{eq:scores}. Each polar edge has the same supporting circle and
the same outgoing tangent as in \(\mathcal P_k\) by the local sector
condition. There is only one embedded arc on that circle to its
prescribed other endpoint with this initial tangent. The labelings
agree by the inward normals.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By existence and Propositions~\ref{prop:prism} and~\ref{prop:normal},
any minimizer is the inverse image of a partition \(\mathcal P_k\)
under the conformal map just constructed. Measured on \(\mathcal P_k\), the
original areas have density
\[
 \rho(x)=(\alpha+\beta\cdot x)^{-2},\qquad \alpha>|\beta|.
\]
Let a reflection in a plane through the origin exchange two faces of
\(\mathcal P_k\). Either open face is connected and disjoint from its
reflection, so it lies strictly on one side of the plane. If \(\beta\)
has a nonzero component normal to the plane, the values of \(\rho\)
at a point and its reflection are strictly ordered the same way
throughout this face. Integrating gives unequal original areas.

Equatorial reflection exchanges the caps, and two distinct vertical
mirrors exchange pairs of belt faces. Their normals span \(\R^3\).
Equal areas therefore force \(\beta=0\). The constant length factor
of the inverse map is one by total area, so it is an isometry. Now
\(\mathcal P_k\) itself has equal areas, forcing \(k=k_*\) by
Section~\ref{sec:model}. The bounds for \(J_*\) give the asserted
minimum.
\end{proof}

\section{Certificates and replay}\label{sec:certificate}

The archive at \href{https://doi.org/10.5281/zenodo.25749219}{doi:10.5281/zenodo.25749219} contains the paper, its source and
the verification files. The paper is licensed
under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}
and the verification files under the MIT license. The two checks used
in the proof require only the standard library of Python~3.9 or later.
From the directory containing \code{pressure.json}, run
\begin{verbatim}
python3 -I scalar_check.py
python3 -I pressure_check.py
\end{verbatim}

\subsection*{Scalar bounds}
The first program uses intervals with integer endpoints in units of
\(10^{-36}\). Products and reciprocals are rounded outwards by integer
division, and square roots use integer square roots. For \(0\le x<1\)
it evaluates
\[
 \arcsin x=2\arctan\frac{x}{1+\sqrt{1-x^2}}
\]
by enclosing the alternating arctangent series between the sums of
60 and 61 terms. It computes \(\pi=6\arcsin(1/2)\). The program checks
the signs in the root bracket separately, then evaluates
\eqref{eq:polar} and \(J_*\) on the full bracket. It also checks the
scalar inequalities used in Sections~\ref{sec:large}
and~\ref{sec:pressure}.

\subsection*{Pressure certificate}
The second program uses exact fractions. The function
\code{inequalities} generates the rows of \eqref{eq:base}, the
nonadjacency row when applicable, and the nine rows of \eqref{eq:flux}.
The function \code{check\_leaf} sums the rows with the supplied weights
and checks \eqref{eq:separation}. The table gives the smallest value of
the left side minus the right side of \eqref{eq:separation} in each
tree, with the integer weights as stored.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
\(T\)& \(D_0\)& Leaves & Minimum difference\\
\midrule
\(\{0\}\)   & \(71/200\)&15& \(70341/500\)\\
\(\{0,1\}\) & \(1/2\)&19& \(89273/500\)\\
\(\{0,2\}\) & \(1/2\)&30& \(89273/500\)\\
\(\{0,3\}\) & \(1/2\)& 9& \(441171/500\)\\
\bottomrule
\end{tabular}
\end{center}
No linear programming solver is needed for verification. The preceding
sections prove the geometric reduction to these inequalities.

\subsection*{Supplemental checks and negative controls}
The command \code{bash verify.sh} runs both programs, two supplemental
checks and four negative controls. The script succeeds only if all
four checks pass and each deliberate error is rejected for the expected
reason.

The program \code{audit\_pressure.py} clears denominators and verifies
the trees by combining curvatures before bounding their coefficients.
If \(U_i\) is the sum of the multipliers of the rows \eqref{eq:flux}
with \(i\in S\), the combined normalized curvature coefficient on
type \((i,j,s,t)\) is
\[
 \bigl(U_i(1-s)-U_j(1-t)\bigr)(d_i-d_j).
\]
The sign of the first factor determines which bound on the pressure
difference to use. The program \code{audit\_identities.py} checks the
squared height equation in \eqref{eq:polar}, the derivation of
\eqref{eq:cot} and the chord quartic by rational polynomial
interpolation. Its grids have more distinct values in each variable
than the corresponding degree after clearing denominators.

Each of the four commands below must exit with nonzero status. In order, they lower the competitor
ceiling to \(13.430\), substitute a zero combination for the first
tree, remove half of a split and reverse the final tangent sign in the
chord calculation.
\begin{verbatim}
python3 -I scalar_check.py --control-round-down
python3 -I pressure_check.py --control-zero
python3 -I audit_pressure.py --control-missing-half
python3 -I audit_identities.py --control-end-sign
\end{verbatim}

\section*{AI declaration}
The author chose the problem, set the target statement and the standards
of verification, and directed the work. AI systems were used extensively
in developing the proof and code, independent review, literature search
and drafting. The computational certificates use exact integer and
rational arithmetic, including outward-rounded integer intervals, and
can be replayed from the archived files as described in
Section~\ref{sec:certificate}. The author takes full responsibility for
the content of this paper.


\begin{thebibliography}{99}

\bibitem{Bernstein}
F. Bernstein,
\emph{Über die isoperimetrische Eigenschaft des Kreises auf der
Kugeloberfläche und in der Ebene},
Math. Ann. \textbf{60} (1905), 117--136.

\bibitem{Bogosel}
B. Bogosel,
\emph{The spherical cube and the least-perimeter partition of the sphere
into six equal areas},
preprint, \href{https://hexagonmath.org/abs/2612.06015}{Hexagon 2612.06015v1}
(2026).

\bibitem{BO}
B. Bogosel and É. Oudet,
\emph{\href{https://doi.org/10.1080/10586458.2016.1223570}{Partitions
of minimal length on manifolds}},
Exp. Math. \textbf{26} (2017), no.~4, 496--508,
\arxiv{1606.02873v1}.

\bibitem{Cox}
S. J. Cox,
\emph{\href{https://pure.aber.ac.uk/ws/portalfiles/portal/103709/sph2d_2.pdf}{Calculations
of the minimal perimeter for \(N\) deformable bubbles of equal area
confined to the surface of a sphere}},
manuscript, Aberystwyth University (2008).

\bibitem{CF}
S. J. Cox and E. Flikkema,
\emph{\href{https://doi.org/10.37236/317}{The minimal perimeter for \(N\)
confined deformable bubbles of equal area}},
Electron. J. Combin. \textbf{17} (2010), no.~1, R45,
with corrigendum, pp.~24--25.

\bibitem{Engelstein}
M. Engelstein,
\emph{\href{https://doi.org/10.1007/s00454-009-9197-8}{The least-perimeter
partition of a sphere into four equal areas}},
Discrete Comput. Geom. \textbf{44} (2010), 645--653.

\bibitem{Hales}
T. C. Hales,
\emph{The honeycomb problem on the sphere},
preprint, \arxiv{math/0211234} (2002).

\bibitem{Masters}
J. D. Masters,
\emph{\href{https://doi.org/10.2307/44153944}{The perimeter-minimizing
enclosure of two areas in \(S^2\)}},
Real Anal. Exchange \textbf{22} (1996/97), no.~2, 645--654.

\bibitem{MN}
E. Milman and J. Neeman,
\emph{The structure of isoperimetric bubbles on \(\R^n\) and \(S^n\)},
Acta Math. \textbf{234} (2025), 71--188, \arxiv{2205.09102v4}.

\bibitem{MNconnected}
E. Milman and J. Neeman,
\emph{On the connectedness of a minimizing cluster's boundary},
preprint (2025), \arxiv{2512.15403v1}.

\bibitem{Morgan}
F. Morgan,
\emph{\href{https://msp.org/pjm/1994/165-2/pjm-v165-n2-p07-s.pdf}{Soap
bubbles in \(\R^2\) and in surfaces}},
Pacific J. Math. \textbf{165} (1994), no.~2, 347--361.

\bibitem{Quinn}
C. Quinn,
\emph{\href{https://scholar.rose-hulman.edu/rhumj/vol8/iss2/11/}{Least-perimeter
partitions of the sphere}},
Rose-Hulman Undergrad. Math. J. \textbf{8} (2007), no.~2, Article~11.

\end{thebibliography}
\end{document}